\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.76in,top=1.13in,headheight=15pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\definecolor{navy}{HTML}{172D40}
\definecolor{sea}{HTML}{11665E}
\definecolor{graytext}{HTML}{506277}
\usepackage[colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
  pdftitle={Two cases of Eto's Question 4.7},
  pdfauthor={David Gehring},pdfsubject={Modular comparison and exact asymptotic restriction of rational three-tensors}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\sect}[1]{\section[#1]{\color{navy}#1}}
\newcommand{\lead}[1]{\textbf{\color{sea}#1}\enspace}
\newcommand{\Q}{\mathbb Q}

\newcommand{\M}{\preceq_{\mathrm M}}
\newcommand{\E}{\lesssim}
\newcommand{\D}{\mathsf D}
\newcommand{\W}{\mathsf W}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\base}{https://github.com/skippyssk/ResearchPapers}
\newcommand{\pin}{c5e988f66ff0f00b9b792a4b7267361ff5711580}
\newcommand{\archive}{\base/blob/\pin/restrictions/II/Rank-tests-Lean.zip}
\newcommand{\eto}[2]{\href{https://hexagonmath.org/pdf/2612.04265v2\#page=#1}{#2}}
\begin{document}
\thispagestyle{first}
{\color{sea}\small\textsc{Rational tensor restrictions \enspace / \enspace I}\hfill
\href{\archive}{Lean 4 sources}}\par
{\color{sea}\hrule height 1.15pt}
\vspace{15pt}
{\color{navy}\fontsize{24}{28}\selectfont\bfseries Two cases of Eto's Question 4.7\par}
\vspace{5pt}
{\large\color{navy}Modular comparison and exact asymptotic restriction\\of rational three-tensors\par}
\vspace{9pt}
{\large David Gehring}\par
\vspace{8pt}
\begingroup\small
\lead{Abstract.} Can a tensor transformation that allows both a small real
error and a highly divisible error be replaced by an exact transformation
at the same asymptotic rate? We prove this for rational three-tensors when
either tensor has all three flattening ranks at most two. We also prove it
for a diagonal target and a supply with tight support. In the second case,
one supported triple of words must meet three size bounds simultaneously.
This necessity holds without tightness. The general question remains open
in this work.
\par\endgroup

\sect{The question and the two answers}
Let $X$ be the tensor we want and $Y$ the tensor we have. Both have
rational entries and three finite, nonempty index sets, possibly of different
sizes for $X$ and $Y$. Write $X\M Y$ for Eto's modular comparison and
$X\E Y$ for exact asymptotic restriction over $\Q$. Section~2 defines both
tests. The direction $X\E Y\Rightarrow X\M Y$ is known \cite[Prop.~4.6]{eto}.
We address the converse in \eto{18}{Question 4.7} for three sites.
\[
 \boxed{\quad X\M Y\quad\stackrel{?}{\Longrightarrow}\quad X\E Y .\quad}
\]
At site $i$, group the other two indices into a single column index.
The resulting matrix has rank $r_i(X)$ over $\Q$. Write
$\D_m=\sum_{j=1}^m e_j\otimes e_j\otimes e_j$ for the size-$m$ diagonal.

\begin{theorem}[Small flattenings]\label{small}
Suppose $\max_i r_i(X)\le 2$ or $\max_i r_i(Y)\le 2$. Then
$X\M Y$ if and only if $X\E Y$.
\end{theorem}
The bound concerns all three ranks on one side. There is no bound on
the dimensions of the other tensor. In particular, a target with ranks
$(2,2,2)$ may be compared with an arbitrary supply.

\begin{theorem}[Diagonal target]\label{tight}
Let $m\ge1$. Suppose there are injective integer labels $a_i$ on the
three index sets of $Y$ such that $a_1(x)+a_2(y)+a_3(z)$ is constant
whenever $Y(x,y,z)\ne0$. Then $\D_m\M Y$ if and only if $\D_m\E Y$.
\end{theorem}
This condition is called \emph{tight support}. The nonzero entries may
be arbitrary nonzero rationals. Neither theorem assumes the other.

\lead{Reading guide.} Sections~3 and 4 explain why two tensors with the
same three ranks can behave differently. Section~5 proves Theorem~1.
For Theorem~2 read Sections~3 and 6 together.
\clearpage

\sect{What is allowed at each power?}
Write $I_i$ and $J_i$ for the index sets of $X$ and $Y$. In $X^n=X^{\otimes n}$
each index is a word in $I_i^n$. At a triple of words the entry is the product
of the $n$ corresponding entries of $X$. A product image of $Y^n$ is
\[
 A Y^n=(A_1\otimes A_2\otimes A_3)Y^n,\qquad
 A_i\in\Q^{I_i^n\times J_i^n}.
\]
A local matrix acts on an entire word. Different summands can use different
matrices. A sum of $k$ images is equivalently a restriction of $k$ direct-sum
copies, by expanding the common copy index.

\lead{Exact asymptotic restriction.} We write $X\E Y$ if for every
$\varepsilon>0$ and every sufficiently large $n$ there exist rational
local matrices with
\begin{equation}\label{exact}
             X^n=\sum_{j=1}^k A^{(j)}Y^n,\qquad 0\le k\le e^{\varepsilon n}.
\end{equation}
There is no height bound. Exactness refers to the equality at each such
power. We do not require an exact map from a single copy of $Y$ to $X$.

\lead{Modular comparison.} In \eto{15}{Definition 4.1} of \cite{eto},
$X\M Y$ means that for every $\varepsilon>0$ and integer $c\ge1$ there
are integers $H,N\ge1$ such that for \emph{every} $n\ge N$,
\begin{equation}\label{mod}
 X^n=\sum_{j=1}^k A^{(j)}Y^n + 2^{cn}Z + L,\qquad
 k\le 2^{\varepsilon n},\qquad \norm{L}\le 2^{-cn}.
\end{equation}
Here $Z$ is integral and the norm is the largest absolute entry. Each
matrix entry is dyadic, has magnitude at most $2^{Hn}$ and has denominator
dividing $2^{Hn}$. The witnesses can depend on $n$. The height rate $H$
must work at every sufficiently large power. The bases $e$ and $2$ in
the term budgets are interchangeable by rescaling $\varepsilon$.

\lead{Why the implication takes work.}
The integer array $Z$ can have very large entries. Increasing $c$ makes
$L$ smaller but does not make $2^{cn}Z$ small over the reals. Also the
height rate and the starting power may depend on $c$. Thus one cannot
fix $n$ and simply let $c$ tend to infinity.

\lead{Basic implications.} For $Y\ne0$ the implication from \eqref{exact}
to \eqref{mod} is \cite[Prop.~4.6]{eto}. For $Y=0$ the exact test forces
$X=0$, and the empty sum works. Both relations are transitive. For
\eqref{exact}, compose using half the desired rate at each step.

For \eqref{mod}, first fix a witness family from the intermediate tensor
to the target at half rate and precision $c+1$. Let $H$ be its height rate.
The sum of the absolute entries in any row of the combined map is at most
$2^{Fn}$ for a fixed $F$, by the bounds on the entries, dimensions and
number of terms. Use half rate and integer precision $c'>c+1+F+3H$
for the inner comparison. Each product of three outer entries loses at
most $3Hn$ powers of two in divisibility. The new small error is bounded
by $2^{(F-c')n}$ in addition to $2^{-(c+1)n}$. Matrix products still have
linear height. These bounds give \eqref{mod}.
\clearpage

\sect{A necessary test for diagonal targets}
For a word $u$ write $[u]$ for all its distinct reorderings, called its
\emph{type class}. A triple $(u_1,u_2,u_3)$ is supported if
$Y(u_{1j},u_{2j},u_{3j})\ne0$ at every position $j$.

\begin{lemma}[Simultaneous types]\label{types}
If $\D_m\M Y$, then for each $\delta>0$ and all sufficiently large $n$
there exists a supported triple of length $n$ satisfying
\begin{equation}\label{room}
              |[u_i]|\ge m^n e^{-\delta n}\qquad(i=1,2,3).
\end{equation}
The same triple must work for all three sites. Tightness is unnecessary.
\end{lemma}

\lead{Why simultaneous?}
For example, suppose the only allowed triples are $100,010,001$.
At length six a single site can contain three ones, giving
$\binom63=20$ reorderings. But three such words would need nine ones
between them, while a supported triple has exactly six. At least one
site has at most two ones and hence at most $15$ reorderings.
The lemma tests all three sites on a \emph{single} triple of words.

\begin{proof}
Set $d=m^n$. At site $i$ call a word bad if its class is too small
in \eqref{room}. There are at most $(n+1)^{|J_i|}$ count vectors, so the
number of bad words is at most $(n+1)^{|J_i|}d e^{-\delta n}$. Take
\eqref{mod} with $\varepsilon\log 2<\delta/2$ and $2^c>2m^3$.

\lead{Eliminating the bad words.}
Collect the columns of all $A_i^{(j)}$ indexed by bad words into a
matrix $C_i$ with $d$ rows. It has at most
$s_i=(n+1)^{|J_i|}d e^{-\delta n/2}$ columns. Multiplication by $2^{Hn}$
makes it integral with entries bounded by $2^{2Hn}$. As $b$ runs over
$\{0,1\}^d$, the row $b^\top 2^{Hn}C_i$ takes at most
\[
       (2d\,2^{2Hn}+1)^{s_i}=2^{o(d)}
\]
values since $ns_i=o(d)$. Some fiber has at least $2^{d-o(d)}$ points.
Subtract one of them from all the others. These signed differences
annihilate $C_i$ and span a space $U_i$ of codimension $o(d)$ over $\Q$.
Indeed, an affine space of dimension $r$ contains at most $2^r$ cube
vertices, by projection onto $r$ independent coordinates.

\lead{A diagonal survives.}
The trilinear form $\sum_{a=1}^d b_1(a)b_2(a)b_3(a)$ cannot vanish
on $U_1\times U_2\times U_3$ when the three codimensions sum to less
than $d$. Choose $b_1$ nonzero on $\dim U_1$ pivot coordinates. The
resulting diagonal matrix has rank at least $\dim U_1$. Restriction to
$U_2,U_3$ loses at most their combined codimensions. By trilinearity
we can therefore take all three rows among the signed differences.

If no supported triple avoids the bad words, these three rows kill every
product image in \eqref{mod}. The diagonal gives a nonzero integer of
absolute value at most $d$, within $d^3 2^{-cn}<1$ of a multiple of
$2^{cn}$. Since $d<2^{cn}$ this is impossible.
\end{proof}
\clearpage
\sect{Why ranks alone do not decide the comparison}
Use indices $0,1$ for binary tensors, with $e_{ijk}=e_i\otimes e_j\otimes e_k$.
Two tensors with identical flattening ranks $(2,2,2)$ are
\[
     D=\D_2=e_{000}+e_{111},\qquad
     \W=e_{100}+e_{010}+e_{001}.
\]
They exhibit the distinction needed in Theorem~\ref{small}.

\begin{lemma}\label{dw}
We have $\W\E D$ but $D\not\M\W$.
\end{lemma}
\begin{proof}
Let $P(z)=(e_0+ze_1)^{\otimes3}-e_0^{\otimes3}$. Each rational evaluation
is a product image of $D$ since the minus sign can be placed at one site. The
lowest term is $z\W$, so the coefficient of $z^n$ in $P(z)^{\otimes n}$
is $\W^n$. Interpolation at $3n+1$ distinct rational points expresses it
as a sum of that many product images of $D^n$. Absorb interpolation
coefficients at the first site. This proves \eqref{exact}.

Conversely, every supported word triple for $\W^n$ contains exactly $n$
ones in total. Some word has $k\le n/3$ ones. Its type class has size
\[
 \binom nk\le (1+1/2)^n 2^k\le (3/2^{2/3})^n.
\]
The base is strictly less than two. Taking
$0<\delta<\log(2^{5/3}/3)$ contradicts Lemma~\ref{types} for $m=2$.
\end{proof}

\lead{The role of the field.}
For rational tensors $S,T$, suppose one product of local matrices over
$\overline{\Q}$ sends $T$ to $S$. Its entries lie in a single number field
$K$ of degree $s$. Then $S\E T$ over $\Q$. To see this, choose a basis
$b_1,\ldots,b_s$ of $K$ over $\Q$ and a rational linear functional
$\pi:K\to\Q$ with $\pi(1)=1$. For every $n$ first form the whole
word matrices $A_i^{\otimes n}=\sum_{j=1}^s b_j B_{ij}$ with rational
$B_{ij}$ depending on $n$. Applying $\pi$ entrywise gives
\[
 S^n=\sum_{j,k,l=1}^s\pi(b_jb_kb_l)
       (B_{1j}\otimes B_{2k}\otimes B_{3l})T^n .
\]
The cost is at most $s^3$ terms for every $n$. Expanding before taking
the power would give an exponential bound. This argument does
not assert rational single-copy equivalence.

\lead{Example.}
The rational tensor with slices $I_2$ and
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
has pencil determinant $x^2+y^2$. No nonzero rational combination has
rank one. Over $\Q(\sqrt{-1})$ the two independent singular slices have
rank one and sum to $2I_2$ after choosing coefficients $(1,\pm\sqrt{-1})$.
Their row and column factors are therefore independent on both sides.
This gives the diagonal class over the extension and costs at most eight
rational product images per power in either direction.
\clearpage

\sect{The small-flattening theorem}
\begin{lemma}\label{rank}
If $X\M Y$, then $r_i(X)\le r_i(Y)$ at each site.
\end{lemma}
\begin{proof}
Fix a site. Suppose $r=r_i(X)>s=r_i(Y)$. Take a nonsingular
$r$-rowed minor of the flattening of $X$ and use the corresponding
$n$-fold minor in \eqref{mod}, of size $d=r^n$. Write $A$ for the
restricted sum of product images. Its rank is at most $2^{\varepsilon n}s^n$,
since matrix rank cannot increase under local maps. Choose $\varepsilon$
so this is $o(d/n)$. Let $a\ge1$ clear the denominators of $X$, and choose
$2^c>2r\max(1,a,\norm{aX})$.

The entries of $A$ have a common denominator and numerators bounded
exponentially in $n$. Indeed a common denominator is $2^{3Hn}b^n$ for
$b$ clearing $Y$, and the sum has exponentially many bounded-height
products. Apply the cube count from Section~3 to a column basis of $A$
after clearing denominators. There is a nonzero signed row annihilating
$A$. Applied to the target minor scaled by $a^n$, it gives a nonzero
integer row of norm at most $d\norm{aX}^n<2^{cn}$. Each entry is within
$d a^n 2^{-cn}<1$ of a multiple of $2^{cn}$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{small}]
Assume $X\M Y$. Lemma~\ref{rank} reduces either hypothesis to
$r_i(X)\le2$ for every $i$. If $X=0$, use the empty sum. If $r_1(X)=1$, write
$X=v\otimes B$ with $B$ a matrix of rank $r\le2$, permuting sites if
needed. A contraction of $Y$ at site one has rank at least $r$. For
$r=1$ this follows from $Y\ne0$. For $r=2$, suppose for contradiction that
every contraction has rank at most one. Consider their linear span,
which is itself the space of contractions. Its nonzero elements then share a
common left or right factor. Indeed two rank-one matrices independent
on both sides would have a rank-two sum. Once a pair is independent
on one side, comparison with both forces the same line on the other.
This contradicts Lemma~\ref{rank} at site two or three. Any matrix of rank at least $r$
admits $B$ as a left and right image. Composing the chosen contraction
with insertion of $v$ therefore gives $X$ from $Y$.

It remains that $r_i(X)=2$ and $r_i(Y)\ge2$ for all $i$. Apply
Christandl, Gesmundo and Zuiddam \cite[Thm.~1.10]{cgz} over
$\overline{\Q}$. Each tensor is equivalent to $\W$ or supplies $D$ by
a single product map. Here equivalence means that such maps exist in
both directions.
For $X$, the latter means equivalence to $D$. Indeed, restricting to the
three flattening column spaces writes $X$ in format $2\times2\times2$
with local left inverses. Any maps onto $D$ in this format are invertible.

By Section~4 these comparisons descend asymptotically to $\Q$.
If $Y$ supplies $D$, Lemma~\ref{dw} gives either target. If $Y$ is
equivalent to $\W$, a $\W$ target follows too. A $D$-class target would
give $D\E X\M Y\E\W$, hence $D\M\W$, contradicting Lemma~\ref{dw}.
This proves the missing implication. Section~2 gives the reverse.
\end{proof}

\lead{The four cases.}
Row labels give the target class and columns give what the supply can
produce. This table applies when all three target ranks equal two.
\begin{center}\small
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}lll@{}}
\hline
Target & Supply gives $D$ & Supply equivalent to $\W$\\ \hline
$D$ & Use the diagonal & Modular hypothesis impossible\\
$\W$ & Interpolate (Lemma~\ref{dw}) & Compose the equivalences\\ \hline
\end{tabular}
\end{center}
\clearpage

\sect{From simultaneous types to an exact diagonal}
An induced matching is a collection of disjoint triples whose endpoints
support no further triples. This last requirement matters. If a mixed
triple survived on the selected indices, the projected tensor could have
an off-diagonal entry. We show that the three large type classes contain
an induced matching large enough for the term budget in \eqref{exact}.

\begin{proof}[Proof of Theorem~\ref{tight}]
By Sections~2 and 3 it remains to derive $\D_m\E Y$ from
\eqref{room} under tightness. We give the matching argument from the
tight-support method of Strassen \cite{str,cvz}. Fix $\varepsilon>0$,
put $\eta=\varepsilon/6$ and use \eqref{room} with $\delta=\eta$ at
each sufficiently large $n$.

\lead{Count all collisions.}
Use the three type classes as vertex sets of sizes $V_i$. Take as edges
\emph{all} supported triples in their product. There are $E\ge1$ edges.
Simultaneous permutations act transitively on each vertex set, so each
vertex there has degree $E/V_i$. Set $V=\min_i V_i$ and $\Delta=E/V$.
Two distinct edges share at most one vertex, since two words determine
the third by tightness. Each edge meets at most $3\Delta$ others.

\lead{Select a common residue.}
Let the integer $B$ bound the absolute values of the labels and set $C=4B+6$. By
Bertrand's postulate take a prime $C\Delta<p<2C\Delta$. In $\mathbb F_p$
choose a set $S$ without nonconstant three-term progressions and with
$2p/|S|\le e^{\eta n}$. Indeed Behrend's bound \cite{beh} on an interval
of length $\lfloor p/2\rfloor$ gives $p/|S|\le\exp(O(\sqrt{\log p}))$,
with no wrap-around, and $\log p=O(n)$ since $E$ is at most exponential.

Write $a_i(u)$ for the vector of letter labels along a word, and $b$ for
their constant support sum per position. Choose independent uniform
$h\in\mathbb F_p^n$ and $\alpha,\beta\in\mathbb F_p$. Label the vertices by
\begin{align*}
 h_1(x)&=\alpha+h\cdot a_1(x),\qquad h_2(y)=\beta+h\cdot a_2(y),\\
 h_3(z)&=(\alpha+\beta+h\cdot(b\mathbf1-a_3(z)))/2.
\end{align*}
Retain vertices labelled in $S$. On every edge $h_1+h_2=2h_3$,
so retention forces equality of all three labels. Each edge survives
with probability $|S|/p^2$ by the two offsets. Conditional on survival,
$h$ is still uniform. A distinct edge sharing a vertex must match the
common label at a changed site. This imposes a nonzero linear equation
on $h$ since the label vectors differ modulo $p$. Its probability is $1/p$.

\lead{Extract the diagonal.}
By the union bound, some choice leaves at least
$T\ge E|S|/(2p^2)$ isolated edges since $3\Delta/p\le1/2$.
Their endpoints induce exactly these edges. Project to them, relabel and
divide each nonzero coefficient out at one site to obtain $\D_T$.
Now $V\le 2C e^{\eta n}T$, hence $m^n\le 2C e^{2\eta n}T$.
Partition the $m^n$ diagonal positions into batches of size at most $T$.
Each batch costs one product image, and
$\lceil m^n/T\rceil\le e^{\varepsilon n}$ for all large $n$.
This gives \eqref{exact}.
\end{proof}
\clearpage
\sect{Scope, sources and formal statements}
Theorems~\ref{small} and \ref{tight} answer two restricted forms of
\cite[Question~4.7]{eto}. For the first, the classification over the
algebraic closure is supplied by \cite{cgz}. The extra comparison we need
is the modular obstruction $D\not\M\W$. For the second, the point at
which modular information enters is Lemma~\ref{types}. The matching
construction uses tightness only after that lemma. For a general target,
isolating diagonal entries need not reproduce the required coefficients
and dependencies. We draw no conclusion for arbitrary pairs.

\lead{Checking the formal statements.}
The \href{\archive}{source archive} in \cite{src} includes the underlying
Lean modules as dependencies of a later paper in this series. Inside
\code{src/}, begin with \code{Coordinates.lean} for \code{Eto.Dyadic}
and \code{PairExact.lean} for \code{Eto.ExactRestriction}. Their first
argument is the target. In the following table, names in the first two
rows are in the namespace \code{Eto.Small}, the last two in \code{Eto.Tight}.

\begingroup\small
\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}p{.32\linewidth}p{.63\linewidth}@{}}
\hline
\textbf{Module} & \textbf{Declarations and roles}\\ \hline
\code{SmallMain.lean} & \code{small\_demand}, \code{small\_supply} (Theorem~\ref{small})\\
\code{SmallDescent.lean} & \code{algebraic\_descend} (Section~4)\\
\code{TightMain.lean} & \code{necessary} (Lemma~\ref{types}), \code{sufficient} (Section~6)\\
\code{TightMain.lean} & \code{diagonal\_iff}, \code{type\_iff} (Theorem~\ref{tight} and the type test)\\ \hline
\end{tabular}\par\endgroup

The formal proofs take different routes in places. Lean derives the binary
classification directly and uses a general transfer theorem for the type
test. Sections~3--5 give shorter written arguments. The archive's build
guide covers the full source tree. Its separate audit of later results
does not certify the exposition here. The
\href{\base/blob/\pin/restrictions/Reading-extracts.zip}{reading extracts}
include the original audit records but omit dependencies.

\lead{Contributions.}
David Gehring directed the project and maintains the sources.
OpenAI Codex, including the Astra session and delegated agents, generated
the mathematical arguments, Lean code and manuscript. Independent review
of the mathematical interpretation and prior work is welcome.


\begingroup\small
\begin{thebibliography}{6}
\setlength{\itemsep}{2pt}
\bibitem{eto} T. Eto. \eto{18}{\emph{The Integers We Thought We Knew:
Arithmetic Tensor Geometry through the Proofs of Alp\"oge and OpenAI}.}
Hexagon 2612.04265v2 (2026), Definition~4.1 and Question~4.7.
\bibitem{cgz} M. Christandl, F. Gesmundo and J. Zuiddam.
\href{https://arxiv.org/pdf/2212.01668\#page=6}{\emph{A Gap in the Subrank of Tensors}.}
arXiv:2212.01668, Theorem~1.10. See also Lemma~6.2 on field extensions.
\bibitem{str} V. Strassen. Degeneration and complexity of bilinear maps:
some asymptotic spectra. \emph{J. Reine Angew. Math.} 413 (1991), 127--180, Lemma~5.1.
\bibitem{cvz} M. Christandl, P. Vrana and J. Zuiddam.
\href{https://arxiv.org/pdf/1709.07851\#page=31}{\emph{Universal Points in the Asymptotic Spectrum of Tensors}.}
arXiv:1709.07851, Section~4.
\bibitem{beh} F. A. Behrend. On sets of integers which contain no three terms in arithmetical progression.
\emph{Proc. Natl. Acad. Sci. USA} 32 (1946), 331--332.
\bibitem{src} D. Gehring (maintainer).
\href{\base/tree/\pin/restrictions}{\emph{Rational Tensor Restrictions}.}
ResearchPapers, revision \code{c5e988f} (2026). See \code{II/Rank-tests-Lean.zip}.
\end{thebibliography}
\endgroup
\end{document}